\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.1in]{geometry}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\D}{\mathbb D}

\newcommand{\R}{\mathbb R}

\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\less}{\lesssim}
\newcommand{\lo}{\mathrm{lo}}
\newcommand{\hi}{\mathrm{hi}}
\newcommand{\Y}{\mathcal Y}
\newcommand{\X}{\mathcal X}
\newcommand{\V}{\mathcal V}
\newcommand{\Pp}{\mathbf P}
\newcommand{\Ee}{\mathbf E}

\newcommand{\dd}{\,\mathrm d}
\title{A $\nu^{2/3}$ sufficient stability radius for fixed-pitch helical pipe Poiseuille perturbations}
\author{Yin Haining\\\small ORCID: \href{https://orcid.org/0009-0002-0767-5417}{0009-0002-0767-5417}}
\date{4 January 2027 (preprint)}
\input{glyphtounicode}
\pdfglyphtounicode{A}{0041}
\pdfglyphtounicode{B}{0042}
\pdfglyphtounicode{C}{0043}
\pdfglyphtounicode{D}{0044}
\pdfglyphtounicode{Delta}{2206}
\pdfglyphtounicode{E}{0045}
\pdfglyphtounicode{F}{0046}
\pdfglyphtounicode{G}{0047}
\pdfglyphtounicode{H}{0048}
\pdfglyphtounicode{I}{0049}
\pdfglyphtounicode{J}{004A}
\pdfglyphtounicode{K}{004B}
\pdfglyphtounicode{L}{004C}
\pdfglyphtounicode{M}{004D}
\pdfglyphtounicode{N}{004E}
\pdfglyphtounicode{O}{004F}
\pdfglyphtounicode{Omega}{2126}
\pdfglyphtounicode{P}{0050}
\pdfglyphtounicode{Phi}{03A6}
\pdfglyphtounicode{Pi}{03A0}
\pdfglyphtounicode{Q}{0051}
\pdfglyphtounicode{R}{0052}
\pdfglyphtounicode{Rfractur}{211C}
\pdfglyphtounicode{S}{0053}
\pdfglyphtounicode{T}{0054}
\pdfglyphtounicode{U}{0055}
\pdfglyphtounicode{V}{0056}
\pdfglyphtounicode{W}{0057}
\pdfglyphtounicode{X}{0058}
\pdfglyphtounicode{Y}{0059}
\pdfglyphtounicode{Z}{005A}
\pdfglyphtounicode{a}{0061}
\pdfglyphtounicode{acute}{00B4}
\pdfglyphtounicode{alpha}{03B1}
\pdfglyphtounicode{arrowdown}{2193}
\pdfglyphtounicode{asteriskmath}{2217}
\pdfglyphtounicode{b}{0062}
\pdfglyphtounicode{bar}{007C}
\pdfglyphtounicode{bardbl}{2225}
\pdfglyphtounicode{beta}{03B2}
\pdfglyphtounicode{braceleft}{007B}
\pdfglyphtounicode{braceright}{007D}
\pdfglyphtounicode{bracketleft}{005B}
\pdfglyphtounicode{bracketright}{005D}
\pdfglyphtounicode{c}{0063}
\pdfglyphtounicode{chi}{03C7}
\pdfglyphtounicode{colon}{003A}
\pdfglyphtounicode{comma}{002C}
\pdfglyphtounicode{d}{0064}
\pdfglyphtounicode{delta}{03B4}
\pdfglyphtounicode{e}{0065}
\pdfglyphtounicode{eight}{0038}
\pdfglyphtounicode{element}{2208}
\pdfglyphtounicode{endash}{2013}
\pdfglyphtounicode{epsilon1}{03F5}
\pdfglyphtounicode{equal}{003D}
\pdfglyphtounicode{equivasymptotic}{224D}
\pdfglyphtounicode{eta}{03B7}
\pdfglyphtounicode{f}{0066}
\pdfglyphtounicode{ff}{0066 0066}
\pdfglyphtounicode{ffi}{0066 0066 0069}
\pdfglyphtounicode{fi}{0066 0069}
\pdfglyphtounicode{five}{0035}
\pdfglyphtounicode{fl}{0066 006C}
\pdfglyphtounicode{four}{0034}
\pdfglyphtounicode{g}{0067}
\pdfglyphtounicode{gamma}{03B3}
\pdfglyphtounicode{greater}{003E}
\pdfglyphtounicode{greaterequal}{2265}
\pdfglyphtounicode{greaterorsimilar}{2273}
\pdfglyphtounicode{h}{0068}
\pdfglyphtounicode{hyphen}{002D}
\pdfglyphtounicode{i}{0069}
\pdfglyphtounicode{infinity}{221E}
\pdfglyphtounicode{integraldisplay}{222B FE02}
\pdfglyphtounicode{integraltext}{222B FE01}
\pdfglyphtounicode{intersection}{2229}
\pdfglyphtounicode{j}{006A}
\pdfglyphtounicode{k}{006B}
\pdfglyphtounicode{kappa}{03BA}
\pdfglyphtounicode{l}{006C}
\pdfglyphtounicode{lambda}{03BB}
\pdfglyphtounicode{less}{003C}
\pdfglyphtounicode{lessequal}{2264}
\pdfglyphtounicode{lessmuch}{226A}
\pdfglyphtounicode{lessorsimilar}{2272}
\pdfglyphtounicode{lscript}{2113}
\pdfglyphtounicode{m}{006D}
\pdfglyphtounicode{macron}{00AF}
\pdfglyphtounicode{minus}{2212}
\pdfglyphtounicode{multiply}{00D7}
\pdfglyphtounicode{n}{006E}
\pdfglyphtounicode{nabla}{2207}
\pdfglyphtounicode{negationslash}{0338}
\pdfglyphtounicode{nine}{0039}
\pdfglyphtounicode{nu}{03BD}
\pdfglyphtounicode{o}{006F}
\pdfglyphtounicode{omega}{03C9}
\pdfglyphtounicode{one}{0031}
\pdfglyphtounicode{p}{0070}
\pdfglyphtounicode{parenleft}{0028}
\pdfglyphtounicode{parenleftBigg}{0028 FE04}
\pdfglyphtounicode{parenleftbig}{0028 FE01}
\pdfglyphtounicode{parenleftbigg}{0028 FE03}
\pdfglyphtounicode{parenright}{0029}
\pdfglyphtounicode{parenrightBigg}{0029 FE04}
\pdfglyphtounicode{parenrightbig}{0029 FE01}
\pdfglyphtounicode{parenrightbigg}{0029 FE03}
\pdfglyphtounicode{partialdiff}{2202}
\pdfglyphtounicode{period}{002E}
\pdfglyphtounicode{periodcentered}{00B7}
\pdfglyphtounicode{pi}{03C0}
\pdfglyphtounicode{plus}{002B}
\pdfglyphtounicode{prime}{2032}
\pdfglyphtounicode{psi}{03C8}
\pdfglyphtounicode{q}{0071}
\pdfglyphtounicode{quoteright}{2019}
\pdfglyphtounicode{r}{0072}
\pdfglyphtounicode{radical}{221A}
\pdfglyphtounicode{radicalbig}{221A FE01}
\pdfglyphtounicode{rho}{03C1}
\pdfglyphtounicode{s}{0073}
\pdfglyphtounicode{semicolon}{003B}
\pdfglyphtounicode{seven}{0037}
\pdfglyphtounicode{six}{0036}
\pdfglyphtounicode{slash}{002F}
\pdfglyphtounicode{summationdisplay}{2211 FE02}
\pdfglyphtounicode{t}{0074}
\pdfglyphtounicode{tau}{03C4}
\pdfglyphtounicode{theta}{03B8}
\pdfglyphtounicode{theta1}{03D1}
\pdfglyphtounicode{three}{0033}
\pdfglyphtounicode{two}{0032}
\pdfglyphtounicode{u}{0075}
\pdfglyphtounicode{v}{0076}
\pdfglyphtounicode{vextenddouble}{20E6}
\pdfglyphtounicode{w}{0077}
\pdfglyphtounicode{x}{0078}
\pdfglyphtounicode{y}{0079}
\pdfglyphtounicode{z}{007A}
\pdfglyphtounicode{zero}{0030}
\hypersetup{pdfauthor={Yin Haining}}
\begin{document}
\maketitle
\begin{abstract}
We consider perturbations of Hagen--Poiseuille flow in a straight circular pipe of fixed axial period, with prescribed pressure gradient and no-slip boundary. We prove a sufficient $H^2$ stability radius of order $\nu^{2/3}$ in a restricted class: a fixed compatible nonzero screw pitch and zero initial axial mean. The nonzero axial wave decays on the $\nu^{-1/2}$ time scale; the generated axisymmetric mean is bounded by $C\nu^{-1/2}$ times the square of the initial norm and decays on the viscous time scale. The proof uses the fixed-pipe linear estimates of Chen--Masmoudi--Wei--Zhang and the ordinary and special toroidal scalar bounds of Meng. The additional argument is a physical-coordinate graph closure based on a special scalar response class to the actual reverse mixed interaction, rather than an inference of ordinary scalar bounds from a weak-force norm. We do not address arbitrary three-dimensional perturbations, variable pitch, nonzero initial mean, or sharpness of the sufficient radius.
\end{abstract}

\section{Statement and scope}
Let $\Omega=\D\times(\R/L_z\mathbb Z)$, where $\D=\{x_h\in\R^2:|x_h|<1\}$, $L_z>0$ is fixed and $\ell_0=2\pi/L_z$. Write $r=|x_h|$ and $W(r)=1-r^2$. The physical velocity is $W e_3+v$; after subtracting the base pressure gradient its perturbation equation is
\begin{equation}\label{eq:NS}
 \partial_t v+W\partial_zv-2r v_r e_3-\nu\Delta v+\nabla p=-v\cdot\nabla v,\quad
 \operatorname{div}v=0,\quad v|_{r=1}=0 .
\end{equation}
The perturbation pressure is periodic in $z$. The initial datum $v_0$ is real, solenoidal and belongs to $H^2\cap H^1_0$. On the lateral boundary we impose the zero trace, and all axial functions are periodic. Let $P_0$ denote the axial average of the entire vector field.

Fix $c\ne0$. By fixed-pitch helical data we mean that the polar components have Fourier factors $e^{in\theta+i\ell z}$ only when $n=c\ell$, $n\in\mathbb Z$, $\ell\in\ell_0\mathbb Z$. This is invariance under the corresponding screw action on vector fields, including rotation of the vector. We assume this lattice has nonzero admissible labels; otherwise the zero-axial-mean class is trivial. The squared norm of the real field is the sum of the squared modal norms in an orthonormal axial Fourier convention. All constants below may depend on the fixed $c,L_z$, but not on time or viscosity.

\begin{theorem}\label{thm:main}
There are $\epsilon,C,b_0,c_0,\nu_0>0$, depending only on the fixed helical pitch and axial period, such that the following holds. If $P_0v_0=0$, $v_0$ has the above screw symmetry, $0<\nu\le\nu_0$, and
\[
 d:=\norm{v_0}_{H^2(\Omega)}\le\epsilon\nu^{2/3},
\]
then \eqref{eq:NS} has a unique global physical strong solution in this symmetry class. In particular
\begin{align*}
 \norm{(1-P_0)v(t)}_{L^2(\Omega)}
 &\le Cd\,e^{-b_0\sqrt{\nu}\,t},\\
 \norm{P_0v(t)}_{L^2(\Omega)}
 &\le C\nu^{-1/2}d^2 e^{-c_0\nu t}.
\end{align*}
The stronger physical graph $D_{\rm h}(T)$ defined below satisfies $D_{\rm h}(T)\le Cd$ uniformly for finite $T$.
\end{theorem}
The theorem concerns a sufficient radius within a symmetry class. It is not a sharp-threshold statement within that class, and does not assert the same threshold for general zero-mean perturbations.

Existence and fixed-viscosity regularity for helical flows are classical; see Mahalov--Titi--Leibovich \cite{MTL} and the setting for pitch limits in \cite{LFMNT}. The present claim is a quantitative high-Reynolds-number estimate in a fixed-pitch class. For comparison, \cite{CMWZ} obtains a size $O(\nu)$ sufficient condition for arbitrary perturbations, and sharpness of its exponent for uniform closeness to the fixed profile in the unrestricted class. Its off-center crossflow mechanism is excluded by the present symmetry. Meng \cite{Meng} obtains general fluctuation size $O(\nu^{7/8})$ with a separate small-mean assumption; his fixed finite-spectra departure construction at size $\nu^{2/3}$ uses more than one angular label at a common nonzero axial frequency, which is not fixed-pitch symmetry. Hao \cite{Hao} describes a conditional $\nu^{5/6}$ result under zero initial axial mean. These are comparisons of precise hypotheses, not priority claims.

The principal extra difficulty here is that the ordinary scalar estimate requires a raw radial force norm, whereas a reverse mixed interaction can be controlled only in a special weighted weak-source graph. We close a new scalar class under this reverse source, keeping the ordinary class separate. In particular we do not infer ordinary enhanced spatial weights merely from a full first/second derivative response graph.

\subsection{Comparison with the zero-mean near-endpoint candidate}
Li's version 2 \cite{Li}, Theorem 1.2 (p.\ 6), treats the entire zero-axial-mean $H^2$ class for every fixed $\beta>2/3$. Its upper result is explicitly conditional on the CMWZ estimates and on Statement 9.3 (C1--C5), a finite family of computer-checked inequalities. With $\vartheta=\beta-2/3$, the axial and transverse mean bounds there are respectively
\[
 C\nu^{-4/3-\vartheta}d^2,\qquad
 C\nu^{-1/3-\vartheta}d^2,
\]
and the fluctuation is bounded uniformly in time by $Cd$. The exact endpoint $\beta=2/3$ remains open in that work; its constants are not asserted uniform as $\beta\downarrow2/3$. Section 11 separates exact arithmetic certification of the encoded inequalities from the verification that all rows correctly represent the analytic estimates and cover all required cases.

The present result restricts the data to a single compatible nonzero pitch but reaches its exact $\nu^{2/3}$ sufficient radius, with enhanced wave decay and a total generated mean bounded by $C\nu^{-1/2}d^2e^{-c\nu t}$. It does not improve Li's general-data theorem on its full class. Nor does our total-mean estimate dominate each separate component of Li's result: its transverse exponent $-1/3-\vartheta$ can give a smaller bound. No claim of a general zero-mean endpoint or of sharpness follows from the present subclass theorem. Meng's finite-spectrum $\nu^{2/3}$ result likewise remains a necessary comparison; the content here is the full compatible fixed-pitch $H^2$ class, including arbitrary admissible lattice labels and data reaching the axis and wall.

The classical helical global-regularity results \cite{MTL,LFMNT} are logically separate from the high-Reynolds-number quantitative conclusion. In particular we do not claim novelty for helical global existence, for linear enhanced dissipation, or for the imported forced estimates. The proof below keeps the actual physical decomposition and its autonomous source closure as the manuscript's principal additional argument.

\section{Exact physical decomposition}
The screw group preserves \eqref{eq:NS}, the boundary, the prescribed gradient and the base. By local uniqueness the symmetry persists. Consequently $P_0v=M(r,t)e_\theta+q(r,t)e_3$, with zero mean radial component by divergence and regularity. Set
\[
 h=(r^2+c^2)^{1/2},\quad K=r e_\theta-c e_3,\quad
 \Ee=K/h,\quad \Pp=(c e_\theta+r e_3)/h .
\]
The field $\Ee$ is smooth in Cartesian variables, since $r e_\theta=(-x_2,x_1,0)$; we do not assume $\Pp$ is itself smooth at the axis. Denote the nonzero axial wave by $V$, and split each wave physically into
\[
 V=P+S,\qquad P=V_r e_r+v_p\Pp,\quad S=u\Ee,\quad u=\Ee\cdot V .
\]
These are smooth solenoidal fields: the pure toroidal field $S$ has zero radial component and its helical axial/angular divergence cancels; subtract it from $V$. Both have zero wall trace. For one signed mode put
\[
 L=|\ell|,\quad N=|n|,\quad \kappa=(n^2+L^2r^2)^{1/2}=Lh,\quad k=\kappa/r,\quad
 \Phi=-irV_r,\quad v_p=-\Phi'/(\ell h).
\]
Here $N=|c|L\ge1$ for every nonzero admissible mode. The last formula is divergence. No-slip implies $\Phi(1)=\Phi'(1)=0$.

For a smooth helical vector $v$, Cartesian differentiation gives
\begin{equation}\label{eq:hecurl}
 \nabla(K\cdot v)=K\times\operatorname{curl}v.
\end{equation}
Indeed $(K\cdot\nabla)v$ equals the infinitesimal planar rotation of the horizontal vector, and $DK$ is this same skew map; the two extra terms in the cross-product identity cancel. In particular $\operatorname{curl}P$ is parallel to $\Ee$. Define
\[
 \begin{gathered}
 T=\partial_r^2+b_T\partial_r-k^2,\quad b_T=1/r-2r/h^2,\quad
 S_{\rm op}=\partial_r^2+(1/r+2r/h^2)\partial_r-k^2,\\
 W_p=T\Phi,\quad \Omega=\operatorname{sgn}(\ell)u/\kappa .
 \end{gathered}
\]
The exact physical curl amplitude is $W_p/(\ell h)$ along $\Ee$; it equals $-v_p'-c^2v_p/(rh^2)+i\ell h V_r/r$. These identities also follow directly from the standard reconstruction
\[
 \begin{aligned}
 V_r&=i\Phi/r,\\
 V_\theta&=-n\Phi'/\kappa^2+\ell r\Omega,\\
 V_z&=-\ell r\Phi'/\kappa^2-n\Omega.
 \end{aligned}
\]
For an axisymmetric or modal scalar pressure, $\Ee\cdot\nabla p=0$.

The scalar operator for $u$ is
\[
 H=-\partial_r^2-r^{-1}\partial_r+k^2+P_o,\qquad
 P_o=\frac{r^2+2c^2}{h^4}.
\]
Set $\alpha=c/h^2$, $A_0=q+cM/r$, and $C_m=rM-cq$. Projecting the physical Laplacian onto $\Ee$ gives $-Hu+C_0$, where
\[
 C_0=-2\alpha v_p'-(\alpha'+\alpha/r+c/(rh^2))v_p+2inV_r/(rh).
\]
For example $\Ee'=\alpha\Pp$, $\Pp'=-\alpha\Ee$ in a fixed radial frame; differentiating the frame twice and including the polar Laplacian curvature gives the stated formula. The exact physical scalar equation is
\begin{equation}\label{eq:scalar}
 (\partial_t+i\ell W+\nu H)u=g_b+\nu C_0+G-i\ell A_0u+F_E,\quad
 g_b=cW' V_r/h,\qquad G=-V_r C_m'/h .
\end{equation}
The nonlinear scalar source is the projection of the full wave-wave quadratic convection. For two wave components, symmetrized negative convection is the sum of the two cross-products with curls minus the gradient of their dot product. Equation \eqref{eq:hecurl} implies that the $P P$ and $S S$ terms have zero $\Ee$ component. For $P_a,S_b$, the dot product and $S_b\times\operatorname{curl}P_a$ are zero; the projected mixed source is
\begin{equation}\label{eq:reverse}
 F_{E,ab}=-h^{-1}P_a\cdot\nabla(h u_b)
 =-V_{r,a}u_b'+\frac{\ell_b}{\ell_a}(\partial_r+1/r)V_{r,a}\,u_b-\frac{h'}h V_{r,a}u_b .
\end{equation}
Both ordered mixed terms are included once by this symmetrization. In particular the radial derivative of the target is not discarded. Its perpendicular companion force is
$-2c u_b(V_{r,a}\Pp-v_{p,a} e_r)/h^2$, since $\Ee\cdot\operatorname{curl}S_b=-2cu_b/h^2$.
All these identities hold physically, with no moving coordinate.

\section{Notation and imported flat estimates}\label{sec:inputs}
Use $\norm{\cdot}$ for $L^2(0,1;\dd r)$, $D_k=(\partial_r,k)$, and $[f]=\norm{e^{bt}f}_{L^2_tL^2(\dd r)}$ on an existing finite interval, where $b=b_0\sqrt\nu$ is a sufficiently small fixed multiple. A bracket containing a spatial supremum denotes the $L^2_t$ norm of that supremum. For $L^4_t$ norms or time suprema the weight is explicitly the analogous $e^{bt}$. All estimates restrict to finite intervals by causality. Modes with $\nu L^2\le2$ are called low; others high. For high input we may use the stronger common weight $e^{2bt}$. The scalar weighted dual $V'$ below is the dual of the closure $V$ of regular zero-wall scalar functions in $\norm{D_k\cdot}$ on $\dd r$.

We use the following exact results from the cited flat linear papers, with $s=1/2$ in \cite{CMWZ}, so that their $L_s^2=L^2(\dd r)$. They are external inputs, not claimed independent new proofs. We record enough of their norms to identify the hypotheses of every application.

\paragraph{Coupled velocity source and low graph.}
In physical flat coordinates the coupled equations are
\begin{align}
 (\nu T-Q)W_p&=g+i\ell c_1\Phi+2\nu n\ell T\Omega,\qquad c_1=4n^2/\kappa^2,\label{eq:coupled1}\\
 (-\nu S_{\rm op}+Q)\Omega&=\chi-2in\Phi/\kappa^2+2\nu n\ell W_p/\kappa^4,\quad Q=\partial_t+i\ell W .\label{eq:coupled2}
\end{align}
For a scalar rough triple $g=g_1'+g_2,\chi$, let
\[
 {\cal G}=\norm{(g_1,g_2/k,Lr\kappa\chi)}.
\]
The explicit velocity-force realization from \cite[Lemma 14.5, Step 4]{CMWZ} is
\[
 F_r=i(g_2-b_Tg_1)/(rk^2),\quad
 F_\theta=ng_1/\kappa^2+\ell r\chi,\quad
 F_z=\ell r g_1/\kappa^2-n\chi.
\]
It has original $\Y$ norm $\less{\cal G}$, and conversely the original force yields such a triple with $\mathcal G\less\norm F_\Y$. The exact original spaces on the pipe, with $w=r^{-1/2}$ and Cartesian angular derivative $\mathcal A=\partial_\theta$, are
\[
\begin{aligned}
\norm{f}_\Y&=\norm{(w(1,\mathcal A,r\partial_z) f_h,rw\partial_z f_3)}_{L^2},\\
\norm{f}_\X&=\norm{((w/r)(\mathcal A^2,r\partial_z,r^2\partial_z^2)f_h,
 w(1,\mathcal A,r\partial_z)\partial_z f_3)}_{L^2}.
\end{aligned}
\]
For low modes, \cite[Lemmas 19.4,19.5,19.7]{CMWZ} with the above realized force give the scalar graph and wall-weighted supremum
\begin{align}
 {\cal P}_\ell&=(\nu L)^{1/4}[W_p]+\sqrt\nu[kW_p]+
 \nu^{5/6}L^{2/3}[W_p']\notag\\
 &\quad+\sqrt L[\sqrt\kappa D_k\Phi]
 +\sup_t\norm{e^{bt}\rho_\ell W_p},\label{eq:pgraph}\\
 {\cal O}_\ell(o)&=L\sup_t\norm{e^{bt}\kappa^2o}
 +\sqrt\nu L[\kappa^2D_k o]+\nu^{5/6}L^{5/3}[r\kappa S_{\rm op} o].
 \label{eq:ograph}
\end{align}
where $\rho_\ell=\min(1,\kappa(1)(1-r))$. The cost is bounded by initial compatible scalar data plus $\nu^{-1/2}[{\cal G}]$. Compatible initial data are bounded by $H^2$ in \cite[Lemma 17.6]{CMWZ}. Lemma 19.7 recovers velocity $\X$ supremum from $\rho_\ell W_p$ and the first toroidal term. The viscous poloidal source $2\nu n\ell T o$ has rough cost $\less N^{-1}\sqrt\nu L[\kappa^2D_ko]$ by \cite[Lemma 14.15, Step 1]{CMWZ}. The flat high velocity estimate \cite[Proposition 21.1, Eqs.\ (21.2)--(21.3)]{CMWZ} controls $e^{2bt}$ $\X$ supremum and $\sqrt\nu$ integrated gradient by $H^2$ data plus $\nu^{-1/2}\norm{e^{2bt}F}_{L^2\Y}$. We only use its flat case.

\paragraph{Scalar ordinary and original special pieces.}
In $u=\kappa o$ convention up to the signed orientation, ordinary zero-data source $g$ has cost
\[
 E_o=\nu^{-1/2}L[r g].
\]
The estimates of \cite[Lemma 19.1]{CMWZ} and \cite[p.\ 8, ordinary sources]{Meng} give
\begin{equation}\label{eq:ocaps}
 \begin{gathered}
 \sup\norm{e^bu}\less L^{-2}E_o,\quad [D_ku]\less\nu^{-1/2}L^{-2}E_o,\\
 L[ru]\less E_o,\quad L[rD_ku]\less\nu^{-1/4}E_o,\\
 [r^{5/3}u]\less\nu^{1/6}L^{-5/3}E_o .
 \end{gathered}
\end{equation}
The exponent in $e^b$ always means $e^{bt}$. These are raw-source estimates, not a consequence of \eqref{eq:ograph} alone. Interpolating the last weight with $[\kappa^2u/r]\less\nu^{-1/2}L^{-1}E_o$ gives $[r^{1/3}u]\less\nu^{-1/6}L^{-7/3}E_o$.

The explicit homogeneous lift $u_{\rm lift}=G_0 u_0$ and its ordinary correction source are as in \cite[Lemma 19.2]{CMWZ}, \cite[Eq.\ (21)]{Meng}; the zero-data drive $u_{\rm drv}$ to $g_b=-2ic\Phi/h$ is exactly the signed source of \cite[Lemma 19.3,14.14]{CMWZ}, \cite[Eq.\ (22)]{Meng}. Fixed pitch gives the following special caps, with cost $E$ bounded by initial data or the actual poloidal graph:
\begin{equation}\label{eq:scaps}
 \begin{gathered}
 \sup\norm{e^bu}\less L^{-2}E,\qquad [D_ku]\less\nu^{-1/2}L^{-2}E,\\
 [r^{1/3}u]\less\nu^{-1/6}L^{-7/3}E,\\
 \sup\norm{e^bD_ku}\less\nu^{-1/3}L^{-5/3}E .
 \end{gathered}
\end{equation}
For clarity, the last driven bound follows from the original differentiated scalar energy estimate (or the identical raised-derivative test below with the derivative source), using $[D_kg_b]\less L^{-1}E$, $L[ru]\less\nu^{-1/6}L^{-4/3}E$, $[D_ku]\less\nu^{-1/2}L^{-2}E$. For the lift the phase derivative bound $|\partial_rG_0|\less\nu^{-1/3}(Lr)^{1/3}$ and $\norm{\kappa D_ku_0}+L\norm{\kappa u_0}\less E$ give the same bound. The ordinary lift correction has $[rg_{\rm lift}]\less\sqrt\nu E/L$. These are precisely the fixed-pitch special estimates used here; their derivations must retain the original low range $\nu L^2\le2$.

\paragraph{Derived elementary caps.}
From \eqref{eq:pgraph}, $\kappa\asymp L,N\asymp L$ imply
\[
 [V_r]\less L^{-2}E,\quad [rV_r']\less L^{-1}E,\quad [v_p]\less L^{-2}E .
\]
For $N\ge2$ original 19.6 gives $\norm{kD_k\Phi}\less\norm{\rho W_p}$ at each instant. Consequently sup $\norm{V_r/r,v_p/r}\less L^{-2}E$ and sup $\norm{V_r'}\less L^{-1}E$. At $N=1$ the fixed pitch fixes $L$; use original 19.7, $B_1=\Phi'-\Phi/r$, $\norm{B_1/r}_{(0,a_0)}\less\norm{\rho W_p}$ on its fixed inner collar and $L\norm{D_k\Phi}\less\norm{\rho W_p}$ outside. This gives the same unweighted derivative and volume bounds, not a spin-zero inverse Hardy. The separate poloidal derivative satisfies $[L\partial_rP_h]\less\nu^{-1/4}E$: use $\Phi''=W_p-b_T\Phi'+k^2\Phi$, and at $N=1$ combine $-\Phi'/r+\Phi/r^2=-B_1/r$. Thus the following point traces follow from one-dimensional wall integration and Cauchy/Young:
\begin{equation}\label{eq:pcaps}
 \begin{gathered}
 \sup |e^b V_r|\less L^{-3/2}E,\\
 \norm{e^b\sup_r|V_r|}_{L^4_t}\less L^{-3/2}E,\\
 [\sup_r\sqrt r |V_r|]+[\sup_r r|V_r|]\less L^{-3/2}E,\\
 [\sup_r|P|]\less\nu^{-1/8}L^{-1}E .
 \end{gathered}
\end{equation}
For example $\sup|V_r|^4\le4\norm{V_r}^2\norm{V_r'}^2$, integrate and use the instantaneous derivative. For $\sqrt r V_r$ integrate the derivative of $r|V_r|^2$ from the wall. For $N\ge2$ also sup $|V_r|/\sqrt r\less L^{-1}E$. High physical modes have the stronger original $\X$ gradient; since $N\asymp L\gtrsim\nu^{-1/2}$ all shifted Cartesian spins comparable, giving all these weaker estimates and 
\[
 [V]\less\nu^{-1/2}L^{-3}E,\quad [\nabla V]\less\nu^{-1/2}L^{-2}E,\quad
 [\sup |V_h/r|]+[\sup|V_z|]\less\nu^{-1/2}L^{-5/2}E.
\]
The high radial derivative of $V_h/r$ is controlled using the angular derivative of $V_h$ in $\nabla\X$ to control $V_h/r^2$. For high toroidal projection these imply the weaker ordinary target caps used below. Every special cap \eqref{eq:scaps} gives instantaneous radial point $\less\nu^{-1/6}L^{-11/6}E$ by GN. All toroidal types satisfying the integrated $r^{1/3}u,D_ku$ bounds have
\begin{equation}\label{eq:tweightedpoint}
 [\sup_r\sqrt r|u|]\less\nu^{-1/3}L^{-13/6}E,
\end{equation}
by GN on $\sqrt r u$ using $\sqrt r\le r^{1/3}$ and $k\ge N/r$. All modal estimates include their inherited time weights.

\section{A special scalar response beyond the ordinary raw-source class}\label{sec:special}

We distinguish the usual low ordinary response from a weaker special class, because the ordinary estimates in \eqref{eq:ocaps} cannot be recovered from a generic weak forcing bound. The goal is to recover precisely \eqref{eq:scaps}, not all the ordinary radial space-time estimates.

\begin{lemma}[Weak scalar inverse with a radial gain]\label{lem:weighted}
Let $w$ have zero initial data and solve $(\partial_t+i\ell W+\nu H)w=g$ with the regular axis condition and Dirichlet wall. Let $\V$ be the completion of regular wall-zero functions in the norm $\norm{D_k f}$ in $\dd r$, and let $\V'$ be its Hilbert dual with pivot $\dd r$. Set $E_w=\nu^{-1/2}L^2[g]_{\V'}$. Then
\[
 \sup_t\norm{e^bw}+ \sqrt\nu [D_kw]\less L^{-2}E_w,\quad
 [w]\less \rho^{-1/2}L^{-2}E_w,\quad
 [r^{1/3}w]\less\nu^{-1/6}L^{-7/3}E_w,
\]
where $\rho=\max(\sqrt{\nu L},\nu L^2)$. 
\end{lemma}

\begin{proof}
In the unweighted radial measure $\dd r$ the form of $H$ is
\[
 a(f,z)=\int_0^1 \big(f'\overline{z'}-r^{-1}f'\bar z+(k^2+P_o)f\bar z\big)\dd r.
\]
Its real part at $f=z$ controls $\norm{D_kf}^2$, by integration of the middle term, since $N^2-\tfrac12\ge N^2/2$. The same real coercivity holds for the adjoint. The reference resolvent $R=(\nu H-\gamma+i y)^{-1}$, $y=\omega+\ell W$, $0\le\gamma\le b$, satisfies
\[
 \norm{R},\norm{R^*}\less\rho^{-1},\quad
 \norm{D_kR},\norm{D_kR^*}\less(\nu\rho)^{-1/2}.
\]
Here and below operator norms are in $\dd r$. To see the $\sqrt{\nu L}$ bound directly, put $a=(\nu/L)^{1/4}$; the sublevel set $|y|\le CLa^2$ has length $O(a)$. Testing the imaginary part with a signed ramp, clipped to the interval and with derivative $O(a^{-1})$, bounds $(La^2)\norm v^2$ by $C(\norm g\norm v+\nu\norm{D_kv}^2+\nu a^{-1}\norm{D_kv}\norm v)$. The mass in the sublevel interval is estimated by one-dimensional GN; this also works for the adjoint drift. The real estimate absorbs the derivative term and gives the bound, first at $\gamma=0$. The alternative $\nu L^2$ bound follows from real coercivity. A Neumann series shifts the inverse to the stated strip by choosing $b_0$ sufficiently small.

If $v$ is supported at radius $R_0\gtrsim a$, its scalar imaginary potential has derivative $\asymp LR_0$ there. Repeat the test with width $h_0=(\nu/(LR_0))^{1/3}\less R_0$ and $\delta_0=\nu/h_0^2\gtrsim\sqrt{\nu L}$. Near mass is $O(h_0\norm v\norm{v'})$. The drift term, including the adjoint case, costs $C\nu\norm{D_kv}^2$. Thus
\[
 \delta_0\norm v^2
 \less \norm f\norm v+\nu\norm{D_kv}^2+(\nu/h_0)\norm{D_kv}\norm v,
 \qquad (\nu H-\gamma+iy)v=f.
\]
Using the real part and Young yields $\norm v\less\delta_0^{-1}\norm f$. This proof includes a collar touching the wall, because the test is Dirichlet.

For the signed test take a smooth nondecreasing function $\eta_0$ equal to $-1$ below $-1$ and $1$ above $1$. On an interval containing a zero $r_*$ of $y$, use $\operatorname{sgn}(y')\eta_0((r-r_*)/h_0)$, restricting the transition to the physical interval at an endpoint. Where $y$ has constant sign the constant sign multiplier suffices, and the same near-sublevel estimate handles a sublevel collar meeting an endpoint. Thus $|\psi'|\le C/h_0$, while outside the collar $y\psi\ge c\delta_0$. The global version uses width $a$ and the fact that a sublevel set of the monotone quadratic potential at height $La^2$ has length at most $Ca$. The adjoint calculation uses the same form domain and real coercivity; it does not impose the original classical radial root on adjoint data.

Localize $u=Rg$ by dyadic radial cutoffs on $a\lesssim r\le1$, constant near the wall. A cutoff at radius $R_0$ is supported on a fixed enlargement of $(R_0/2,2R_0)$ and has first and second derivatives bounded by $C/R_0$ and $C/R_0^2$. On this shell the commutator costs $C\nu(R_0^{-1}\norm{u'}+R_0^{-2}\norm u)$ on a finite enlargement. Multiplying the localized estimate by $R_0^{2/3}$ and square summing gives
\[
 \norm{r^{2/3}u}_{r\ge a}\less\nu^{-1/3}L^{-2/3}
 (\norm g+\nu a^{-1}\norm{D_ku}+\nu a^{-2}\norm u).
\]
The commutator terms are bounded by $C\norm g$, since
\[
 \nu a^{-1}(\nu\rho)^{-1/2}\le C,\qquad
 \nu a^{-2}\rho^{-1}\le C,\qquad \rho\ge\sqrt{\nu L}.
\]
The axis core uses $a^{2/3}\rho^{-1}\less\nu^{-1/3}L^{-2/3}$. The same proof applies to $R^*$. Duality and three-lines interpolation of $r^{2z/3}Rr^{2(1-z)/3}$ yield
\[
 \norm{r^{1/3}Rr^{1/3}}+\norm{r^{1/3}R^*r^{1/3}}\less\nu^{-1/3}L^{-2/3}.
\]
For $z=R^*r^{1/3}f$ the real energy bounds $\nu\norm{D_kz}^2$ by $C(\norm f\norm{r^{1/3}z}+\gamma\norm z^2)$. In the second term use the interpolated bound $\norm{R^*r^{1/3}}\less\rho^{-1/2}\nu^{-1/6}L^{-1/3}$, not merely the global bound. We obtain $\norm{D_kz}\less\nu^{-2/3}L^{-1/3}\norm f$. By duality this proves the claimed weighted weak resolvent. The unweighted weak resolvent follows similarly from the global real energy bound. Apply shifted Fourier Plancherel after zero extension of the source and causal response on the half-line. The integrated $D_k$ estimate and time supremum follow by real energy with the shift term controlled by the unweighted weak resolvent. Restrict back to the actual finite interval. No time derivative of a truncated solution is used.
For the half-line passage, first use smooth sources compactly supported in nonnegative time. The closed sectorial form defines their causal solution; take its Laplace transform initially on $\Re z>0$. The uniform resolvent bounds in the strip permit shifting the inversion line to $\Re z=-b$. Fourier Plancherel on that line gives the bounds for $e^{bt}w$. Approximation in $L^2_t\V'$ then handles the weak sources above. Extending the source by zero after the chosen endpoint and using causality preserves the solution before that endpoint; no derivative of a sharply truncated solution is introduced.
\end{proof}

\begin{lemma}[Raised derivative of the special response]\label{lem:raised}
If additionally $g$ is regular at the axis and wall-zero, and $E_g=\nu^{-1/6}L^{5/3}[g]$, then
\[
 \sup_t\norm{e^bD_kw}\less\nu^{-1/3}L^{-5/3}(E_w+E_g).
\]
Thus this zero-data class satisfies all of \eqref{eq:scaps}.
\end{lemma}
\begin{proof}
Put $p=w'-Nw/r$ and $H_{N+1}=-\partial_r^2-r^{-1}\partial_r+(N+1)^2/r^2+L^2+P_o$. Only the angular centrifugal coefficient changes; $L$ and $P_o$ are unchanged. The differentiated identity (cf.\ \cite[Eq.\ (24)]{Meng}) is
\[
 (\partial_t+i\ell W+\nu H_{N+1})p=(\partial_r-N/r)g+2i\ell r w-\nu P_o'w .
\]
At the wall $w''=-w'$ by the equation, whence $p'=-(N+1)p$. At the axis $p=O(r^{N+1})$. The real $\dd r$ form for $p$ has potential $(N+1)^2-\tfrac12$ over $r^2$ and additional nonnegative boundary term $(N+\tfrac12)|p(1)|^2$. Integrating once against $p$ costs only $\norm g\norm{D_{k,N+1}p}$, with no wall term. Weighted energy gives
\[
 \sup\norm{e^bp}^2\less \nu^{-1}[g]^2+L[rw][p]+\nu[w][p]+b[p]^2.
\]
Use Lemma \ref{lem:weighted}, $[p]\less[D_kw]$ and $[rw]\le[r^{1/3}w]$; every term is bounded by $C\nu^{-2/3}L^{-10/3}(E_w+E_g)^2$. Wall inversion yields
\[
 w(r)/r=-\int_1^{1/r}t^{-N}p(rt)\dd t.
\]
Extend $p$ by zero above one. Minkowski gives $\norm{w/r}\le (N-\tfrac12)^{-1}\norm p$. This is valid also for $N=1$, and implies $\norm{D_kw}\less\norm p$. The argument for smooth solutions extends by regular approximation; the zero initial form is essential.
\end{proof}

\subsection{Reverse source estimates}

Write $a,b$ for signed input labels, $o=a+b$ for a nonzero low output, $L_i=|\ell_i|$. All products below have one exponential weight on each input. With the physical scalar projection the reverse source is exactly
\[
 g_o=\sum_{a+b=o}\left(-V_{r,a}u_b'+{\ell_b\over\ell_a} D^+V_{r,a}u_b
       -{h'\over h}V_{r,a}u_b\right),\qquad D^+=\partial_r+r^{-1}.
\]
It is smooth as a Cartesian scalar, regular at the axis and wall-zero. The following estimates use the poloidal graph caps and the indicated target caps only, regardless of the source history producing the target.

\begin{proposition}\label{prop:reverse}
With a special target satisfying \eqref{eq:scaps},
\[
 \left(\sum_{o\in\lo}L_o^4[g_o]_{\V'}^2\right)^{1/2}\less\nu^{-1/6}D^2,\qquad
 \left(\sum_{o\in\lo}L_o^{10/3}[g_o]^2\right)^{1/2}\less\nu^{-1/2}D^2.
\]
Here $D$ denotes the square-summed input budgets. If the target is ordinary with the full raw-source caps \eqref{eq:ocaps}, or is a high toroidal component, then
\[
 \left(\sum_{o\in\lo}L_o^2[rg_o]^2\right)^{1/2}\less\nu^{-1/6}D^2.
\]
\end{proposition}
\begin{proof}
In $\dd r$, integration by parts in the first term makes the derivative of $V_{r,a}$ carry the coefficient $1+\ell_b/\ell_a=\ell_o/\ell_a$. A $\V$ test controls $N_o/r$ times itself. Thus the weak source costs $\norm{V_{r,a}u_b}+\norm{rV_{r,a}'u_b/L_a}$, with the remaining coefficients bounded by the same factors, using the fixed pitch. If $L_a\ge L_b$, the integrated volume of these two advector quantities is $\less L_a^{-2}E_a$ and the instantaneous special target point is $\less\nu^{-1/6}L_b^{-11/6}E_b$. If $L_b>L_a$, the integrated advector point is $\less\nu^{-1/8}L_a^{-1}E_a$ and the target volume is $\less L_b^{-2}E_b$. Multiplication by $L_o^2$ cancels the large label. The low label has a square-summable reciprocal factor; signed Young proves the first bound.

For the unweighted strong estimate, the poloidal graph implies, for $N_a\ge2$,
\[
 [V_{r,a}/r]\less\nu^{-1/4}L_a^{-9/4}E_a,\quad
 [D^+V_{r,a}]\less\nu^{-1/4}L_a^{-5/4}E_a .
\]
Wall integration of $|V_r|^2$ with reciprocal weights gives $[\sup|V_{r,a}|]\less\nu^{-1/8}L_a^{-13/8}E_a$. The high norms give better factors, e.g.\ $\nu^{-1/2}L_a^{-5/2}$ for the last cap; the exceptional $N_a=1$ has fixed $L_a$ and the unweighted poloidal GN suffices. Pair the radial term with $\sup\norm{D_ku_b}\less\nu^{-1/3}L_b^{-5/3}E_b$. If $L_b\ge L_a$ its weighted cost $L_o^{5/3}$ is $\nu^{-11/24}L_a^{-13/8}E_aE_b$; otherwise use $L_o^{5/3}L_a^{-13/8}\less L_o^{1/24}\less\nu^{-1/48}$, giving $\nu^{-23/48}L_b^{-5/3}E_aE_b$. The curvature term is smaller. For the phase term when $L_b\ge L_a$, use $[\sup|rD^+V_r/L_a|]\less\nu^{-1/8}L_a^{-1}E_a$ and $\sup\norm{u_b/r}\less\nu^{-1/3}L_b^{-8/3}E_b$. This costs $\nu^{-11/24}L_a^{-1}E_aE_b$. If $L_a\ge L_b$ and $N_a\ge2$, use integrated $D^+V_r$ and the special target point; the coefficient is $\nu^{-5/12}L_a^{-7/12}L_b^{-5/6}$. For $N_a=1$ in this ordering both magnitudes are fixed; use the preceding weighted phase argument. Again Young gives the desired sum.

For the ordinary target an additional weighted derivative estimate is required. In measure $r^2\dd r$ test the ordinary scalar equation with $H_bu$, where $H_b=H-r^{-1}\partial_r$ is symmetric in that measure. Its positive form is $\norm{rD_ku}^2+\norm{r\sqrt{P_o}u}^2$. The drift difference contributes at most $C\nu[D_ku]^2$ after Young; the imaginary potential's derivative contributes $CL[r^2u][rD_ku]$. Thus \eqref{eq:ocaps} and $[rg]=\sqrt\nu E_o/L$ imply
\[
 \sup\norm{e^b rD_ku}^2
 \less \nu^{-1}[rg]^2+\nu[D_ku]^2+L[r^2u][rD_ku]+b[rD_ku]^2 .
\]
Interpolating $[r^2u]\le[r^{5/3}u]$ yields $\sup\norm{e^brD_ku}\less\nu^{-1/24}L^{-5/6}E_o$. The axis boundary term vanishes for regular modes, including $N=1$. The resulting $L_t^4$ estimate is
\[
 \norm{e^b rD_ku}_{L_t^4 L_r^2}
 \less \min(\nu^{-7/48}L^{-11/12},\,\nu^{-13/48}L^{-17/12})E_o;
\]
the two bounds respectively use the weighted and global integrated derivative caps. Pairing with the viscosity-free $L_t^4$ radial advector point from \eqref{eq:pcaps}, multiplication by $L_o$, and splitting at $L_b=\nu^{-1/4}$ in the ordering $L_b\ge L_a$ yields at most $C\nu^{-1/6}L_a^{-3/2}E_aE_b$. In the opposite ordering the high-label advector factor absorbs $L_o$ and leaves summable target factors. A high target uses instead its integrated derivative and the advector instantaneous radial point. For the phase term, use $rD^+V_r$ integrated point with target sup volume if $L_b\ge L_a$; if $L_a>L_b$, use instantaneous $\norm{D^+V_r/L_a}$ and $[\sup|ru_b|]\less\nu^{-1/8}L_b^{-1}E_b$ for the ordinary target, by GN on $ru_b$. These cost at most $\nu^{-1/8}(L_a^{-1}+L_b^{-1})E_aE_b$ with the reciprocal on the smaller label. The lower-order term is no larger. All sums are signed lattice sums, not a cutoff on the input labels.
\end{proof}

\section{Physical source estimates}\label{sec:sources}

We prove the estimates on an existing smooth interval, for the graph classes of the preceding section. There is no moving coordinate system. Write $D^2$ for the sum of squares of the combined input budgets and $B=\nu^{-4/3}D^2$. All estimates are uniform in the interval. A bracket denotes the time norm with weight $e^{bt}$; two wave factors carry $e^{2bt}$. 
\begin{proposition}[Physical sources]\label{prop:sources}
The low physical poloidal source generated by the wave convection has rough inverse cost at most $C\sqrt B D$, and the low source from mean-wave convection has rough inverse cost at most $CBD$. The low scalar mean and viscous terms have ordinary cost at most $C(B+\nu^{1/4})D$. The high physical wave and mean-wave sources, modulo genuine pressure gradients, satisfy
\[
 \norm{e^{2bt}F_{\rm wave,hi}}_{L^2\Y}\less\nu^{-1/6}D^2,\qquad
 \norm{e^{2bt}F_{\rm mean,hi}}_{L^2\Y}\less\nu^{-3/4}D^3 .
\]
The mean satisfies the energy and point/gradient estimates displayed in the proof.
\end{proposition}

\subsection{Pure and mixed waves}
For helical modes the physical force norm satisfies $\norm F_\Y\less L(\norm{F_h}+\norm{r F_3})$; no factor $r^{-1}$ occurs here. The vector identity for symmetric convection is
\[
 -P_a\cdot\nabla S_b-S_b\cdot\nabla P_a
 =P_a\times\operatorname{curl}S_b+S_b\times\operatorname{curl}P_a
      -\nabla(P_a\cdot S_b).
\]
For the orthogonal physical split the kinetic dot and the second cross term vanish. The projection perpendicular to $E$ is algebraic, with magnitude bounded by $C|u_b||P_a|$ (the coefficient of the $E$ component of $\operatorname{curl}S_b$ is $-2c/h^2$). Its direct poloidal source is therefore controlled in $\Y$ by
\[
 \nu^{-1/8}L_o L_a^{-1}L_b^{-2}E_aE_b .
\]
The reciprocal on the smaller label is square summable. The remaining $E$ source is precisely that of Proposition \ref{prop:reverse}; it does not contribute to direct poloidal curl.

For two toroidal fields, invariance in the screw direction eliminates the tangent derivative, leaving the radial centrifugal term proportional to $r u_a u_b/h^2$. Choose the pressure primitive from zero radius. Its remaining azimuthal/axial derivatives cost $CL_o^2\norm{p/r}$, where by Cauchy
\[
 |p/r|\less r^{-1/3}\norm{u_a}\norm{r^{1/3}u_b}.
\]
The power $r^{-2/3}$ is integrable in $\dd r$. Put the high label on the instantaneous volume, and use the integrated weighted cap on the low label. The result is $\nu^{-1/6}L_o^2L_{\max}^{-2}L_{\min}^{-7/3} E_aE_b$. This pressure is a genuine periodic gradient, with regular weak gradient at the axis, not a tangential projection imposed on the wall.

For two poloidal fields put $j=c^2/(rh^2)$ and $\omega_i=W_{p,i}/(\ell_i h)$. Their symmetric negative convection, modulo the gradient of their dot product, is the cross product of the two velocities with their vorticities. Radial differentiation of $p=v_{p,a}v_{p,b}$ cancels the two terms involving $v_p'$, leaving radial terms bounded by
\[
 C\big(|v_{p,a}v_{p,b}|/r+L_b|v_{p,a}V_{r,b}|/r+
 L_a|v_{p,b}V_{r,a}|/r\big).
\]
The corresponding pressure companion derivative is $i\ell_o h p/r$. For at least one $N_i\ge2$, put the divided volume factor on a largest-label nonexceptional mode, using its instantaneous $\norm{V_r/r,v_p/r}\less L^{-2}E$, and the other factor's integrated point $\nu^{-1/8}L^{-1}E$. This controls all terms, including the $L_o^2p/r$ pressure derivative, by square-summable smaller-label coefficients times $\nu^{-1/8}E_aE_b$. When both $N_i=1$ the magnitudes are fixed. Same-sign inputs have nonzero output and opposite signs contribute only to the mean. Use a smooth fixed inner cutoff: in the inner disk use the vorticity products $v_p\omega,V_r\omega$ directly, without $p/r$; $\rho\ge c$ there, so the instantaneous $W_p$ volume is bounded and the other factor has integrated point. On the outer disk use the above pressure with cutoff, whose transition derivative is bounded. This handles the actual spin-zero components without a false inverse Hardy.

For the companion vorticity products, the low wall graph gives $\norm{\sqrt{\rho_b}W_{p,b}}_{L^4_tL^2_r}\less\nu^{-1/8}L_b^{-1/8}E_b$. On a fixed outer collar, wall-zero integration gives
\[
 \norm{\sup_r |V_{r,a}|/\sqrt{\rho_b}}_{L_t^4}
 \less (L_a^{-3/2}+L_b^{-1/2}L_a^{-1})E_a .
\]
Use $\rho_b^{-1/2}\less1+(L_b(1-r))^{-1/2}$, wall integration of $V_r$ and its derivative, and the instantaneous and integrated $V_r$ caps; the time $L^4$ point estimate is viscosity-free. Hence $L_o[V_{r,a}W_{p,b}/\ell_b]$ has coefficient $\nu^{-1/8}L_oL_b^{-9/8}(L_a^{-3/2}+L_b^{-1/2}L_a^{-1})$, summable in either input ordering. On the inner disk use $\rho_b\ge c$ and the instantaneous/integrated poloidal caps. For high $b$, use $[W_{p,b}/L_b]\less\nu^{-1/2}L_b^{-2}E_b$ and the instantaneous radial point. In the inner disk and high case the nonexceptional divided point and volume estimates provide the missing largest-label weights; the bounded exceptional label cannot cause a summation loss. These estimates also apply before summation to opposite pairs with the multiplier $L_o$ removed. The exceptional-axis localization is written out in Appendix~\ref{app:axis}. We have obtained raw $\Y$ costs $\nu^{-1/8}D^2$ for pure poloidal and mixed algebraic forces and $\nu^{-1/6}D^2$ for pure toroidal force. The imported rough inverse has multiplier $\nu^{-1/2}$, hence the claimed low wave poloidal cost.

On high output one has $\max(L_a,L_b)\ge L_o/2\gtrsim\nu^{-1/2}$. The only additional raw force is the $E$ reverse scalar, costing $L_o[rg_o]$. If $L_b>L_a$, pair $\sup|V_{r,a}|$ and $[D_ku_b]$ for a cost $\nu^{-1/2}L_b^{-1}L_a^{-3/2}\less L_a^{-3/2}$. If $L_a\ge L_b$ and the target is special, pair $[\sup r|V_{r,a}|]$ with $\sup\norm{D_ku_b}$, costing $\nu^{-1/3}L_a^{-1/2}L_b^{-5/3}\less\nu^{-1/12}L_b^{-5/3}$. For an ordinary or high target in this ordering pair the instantaneous radial point and $[rD_ku_b]$, costing $CL_b^{-1}$. The phase term costs $\nu^{-1/8}L_oL_a^{-1}L_b^{-1}$. These bounds are summable without input cutoffs. The pressure gauges commute with the high projection. This proves the high wave claim.

\subsection{Mean heat bounds and exact companion cancellation}
Let $T_\theta=P_0(V_r V_\theta)$ and $T_3=P_0(V_r V_3)$ be the full physical wave radial stresses, $B_j=\partial_{rr}+r^{-1}\partial_r-j^2/r^2$ and $s=\nu t$. The exact mean equations are
\[
 M_s-B_1M=-\nu^{-1}(\partial_r+2/r)T_\theta,\qquad
 q_s-B_0q=-\nu^{-1}(\partial_r+1/r)T_3 .
\]
Mean radial velocity is zero, its self-convection is a radial pressure, and both mean amplitudes start from zero and vanish at the wall. Actual radial volume and $\sqrt r$ point caps give $\norm{e^{2bt}(T_\theta,T_3)}_{L_t^2L^2(r\dd r)}\less D^2$; mean area energy therefore gives the point and integrated slow gradient bound $C\nu^{-1/2}D^2$. The viscosity-free $L_t^4$ radial advector point gives $\norm{(T_\theta,T_3)}_{L_t^4L^2(\dd r)}\less D^2$. In $\dd r$ the natural weighted gradient heat bound gives $\norm{(M',M/r,q')}_{L_t^4L_r^2}\less\nu^{-1}D^2$.

Here the last bound uses the actual Dirichlet disk heat kernel, not a Stokes kernel. One proof is to decompose radial input/output into dyadic annuli in the spatial Hilbert space $L^2(r^{-1}dx)$. On comparable rings the unweighted $L^2$ time operator norm follows by the divergence-form spectral energy. On separated rings the mixed spatial derivative of the scalar Dirichlet kernel is bounded by $Ct^{-2}e^{-c|x-y|^2/t}$ (and its time derivative by $Ct^{-3}e^{-c|x-y|^2/t}$), using smooth disk short-time scaled parabolic boundary estimates and semigroup splitting. Multiplying by the area factors and the Hilbert weight ratio yields summable annulus coefficients; the causal time convolution has operator size $C/t$ and derivative $C/t^2$. The Hilbert-valued time Calderon--Zygmund theorem then gives $L_t^4$ from its $L_t^2$ bound. Long times use spectral decay. Cylindrical derivatives are actual Cartesian gradient/divergence combinations of smooth spin fields; the weight is in the single spatial Hilbert norm. The slow-to-fast scaling leaves the factor $\nu^{-1}$ shown above. This argument and the more singular spin endpoint below are written out in Appendices~\ref{app:spin} and~\ref{app:mr}.

A sharper mean swirl point bound is necessary:
\[
 \sup_s\norm{M/\sqrt r}_{L^2(\dd r)}\less\nu^{-1/2}D^2.
\]
The source is bounded in $L_t^2(r^{-1}\dd r)$ by $CD^2$: for the toroidal target pair $\sup\norm{V_\theta/r}$ with $[\sup\sqrt r|V_r|]$; for poloidal $N\ge2$ pair the divided radial point and poloidal volume. At $N=1$ the real mean stress is a spin-zero/spin-two cross product: with $\Phi=-irV_r$, the exceptional combination is $B_1^\Phi=\Phi'-\Phi/r$, whose $B_1^\Phi/r$ is controlled on the fixed inner collar by the original 19.7 graph. Wall integration and this estimate give the necessary spin-two factor divided by $\sqrt r$; the spin-zero factor requires no division by $r$. This cancellation is specific to the opposite real Fourier pair. Explicitly, its poloidal contribution is
\[
 T_\theta^P=-\frac{2c}{\ell h^2}
     \operatorname{Re}(V_r\overline{B_1^\Phi})
\]
for each positive-frequency representative of an exceptional real pair. Hence $\|T_\theta^P/\sqrt r\|$ is controlled by the product of $\sup\sqrt r|V_r|$ and $\|B_1^\Phi/r\|$, using respectively the integrated and instantaneous bounds.

For the heat bound, $D_+=\partial_r+2/r$ intertwines $B_2$ with $B_1$ and maps the genuine positive Robin condition $f'(1)+2f(1)=0$ to Dirichlet. In natural $r\dd r$,
\[
 \norm{D_+f}^2=\norm{(-B_{2,R})^{1/2} f}^2
\]
including the positive boundary term $2|f(1)|^2$. Therefore fixed-endpoint dual spectral energy controls $\int_0^s D_+e^{tB_{2,R}}F(s-t)\dd t$ by the time $L^2$ norm of $F$, on comparable-radius blocks, using $\int_0^\infty\lambda e^{-2t\lambda}\dd t=1/2$. On separated blocks put the derivative on the Dirichlet spin-one kernel by integration by parts, without a wall term. Its $L_t^2$ kernel has size $Cd^{-2}$, $d$ the larger radius, and size $Cr_i/r_j^3$ for target radius $r_i\ll r_j$ by spin-one vanishing and target differentiation. Area Cauchy contributes $r_ir_j$ and the critical Hilbert weight ratio $r_j/r_i$. The resulting block coefficients are $r_i/r_j$ or $(r_j/r_i)^2$, summable. This proves the point bound with slow-time factor $\nu^{-1/2}$. No logarithmic integration of the norm $t^{-1/2}$ is used.

For the unweighted radial mean point bound one may use the weaker estimate
\[
 \sup_s\norm{(M,q)}_{\dd r}\less\nu^{-5/8}\sqrt{1+|\log\nu|}\,D^2.
\]
Indeed the divergence heat operator in $L^2(r^{-1}dx)$ has size $Ct^{-1/2}$, and the stress has $L_t^2$ norm at most $C\nu^{-1/8}D^2$ and time supremum at most $CD^2$ in that space. Split age at $\nu^{3/4}$ using the supremum on the recent part and Cauchy--Schwarz on the older part up to unit slow age; the gap handles the tail. The weighted derivative bound follows by the same annuli Gaussian argument, with weight ratio $(r_j/r_i)^{1/2}$.

Now define $B_m=cM+rq$, $a=B_m/h$, $T_m=(rM-cq)E/h$, $P_m=a P_{\rm frame}$. Since $B_1(rq)=rB_0q+2q'$, cancellation in the physical stress is decisive. Put $S=cT_\theta+rT_3$. For opposite real pairs the toroidal contribution to $S$ is zero, while
\[
 S=\sum_{\ell>0}{2\over\ell r}\operatorname{Im}(\Phi\overline{\Phi'}),\qquad
 S'+2j S=-\sum_{\ell>0}{2\over\ell}\operatorname{Re}(V_r\overline{W_p}).
\]
The poloidal $T_\theta^P=cS/h^2$ cancels $2jS$. Therefore
\[
 (B_m)_s-B_1B_m=-2q'+\nu^{-1}\sum_{\ell>0}{2\over\ell}\operatorname{Re}(V_r\overline{W_p})
                           -2c\nu^{-1}T_\theta^T/r .
\]
The equal-pair raw vorticity product bounds above, without $L_o$, give $C\nu^{-1/8}D^2$ in $L_t^2\dd r$ for the sum. The toroidal stress term has the same bound by integrated radial point and instantaneous toroidal volume. Weighted $L_t^2$ heat energy on $\dd r$ controls $q'$ by $C\nu^{-9/8}D^2$. Hence the right side has $L_s^2\dd r$ norm $C\nu^{-5/8}D^2$. The gradient heat fixed endpoint in $L^2(r^{-1}dx)$ follows by the unweighted spectral square on comparable annuli, separated gradient kernel $L_t^2$ size $Cd^{-2}$ and area/weight ratio as above (noncritical exponent $1/2$). It gives
\[
 \sup\norm{B_m',B_m/r}\less\nu^{-5/8}D^2,\quad
 \sup\norm{B_m}\less\nu^{-1/2}D^2,\quad
 \sup|B_m|\less\nu^{-9/16}D^2.
\]
The second uses the mean swirl endpoint and the axial area energy; the third is wall GN.

\subsection{Mean-wave poloidal sources}
The mean toroidal component, paired with the wave toroidal component, has the same legitimate radial pressure primitive; its remaining pressure derivatives cost
\[
 CL^2\sup\norm{\sqrt r\, (rM-cq)/h}[\sup\sqrt r |u|]
 \less \nu^{-5/6} L^{-1/6}D^2 E
\]
by Hardy's inequality for the primitive. The mean toroidal with wave poloidal algebraic force costs $\nu^{-3/4}\sqrt{1+|\log\nu|}D^2E$ by the weaker mean radial point bound and poloidal integrated point. Conversely the mean poloidal with wave toroidal algebraic force is radial, $2c a u/h^2$, with cost
\[
 CL\sup\norm{a/\sqrt r}[\sup\sqrt r |u|]
 \less \nu^{-5/6}L^{-7/6}D^2E.
\]
The pure $E$ parts do not enter direct poloidal curl.

The symmetrized mean poloidal-wave poloidal interaction, modulo gradient of the kinetic dot, has components
\[
 F_r=2j a v_p-i\ell A_0V_r,\qquad F_p=-(a'+ja)V_r-i\ell A_0v_p,\qquad A_0=B_m/r.
\]
The nonadvective part has raw cost $\nu^{-3/4}D^2E$. The exact direct curl of its advection part is
\[
 -i\ell A_0 W_p+i\ell^2 h A_0'v_p .
\]
In the original rough $g_2/k$ norm the first is bounded by $C|B_m W_p|$, and the second by $CL|(B_m'-B_m/r)v_p|$. The first costs $\nu^{-13/16}L^{-1/4}D^2E$, the second $\nu^{-3/4}D^2E$. Thus the original rough cost after $\nu^{-1/2}$ is bounded by $CBD$ in square sum (including the harmless log in the previous paragraph). This is the actual scalar rough force class; no inverse on arbitrary solenoidal negative Sobolev velocity forces is being asserted.

\subsection{Scalar ordinary costs of the mean and viscous terms}
The scalar potential term obeys $L[r i\ell A_0u]\less\nu^{-5/6}L^{-1/6}D^2E$ by the swirl endpoint, axial area bound and \eqref{eq:tweightedpoint}. The true viscous cross has $[r C_0]\less\nu^{-1/4}L^{-1}E$ by the separate physical poloidal derivative estimate. Their ordinary costs are $C(B+\nu^{1/4})D$.

For the gradient term define $C_m=rM-cq$. Its exact equation is
\[
 (C_m)_s-B_0C_m=-2(M'+M/r)-\nu^{-1}D_r^+(h P_0(V_ru)).
\]
Use the actual fixed-endpoint area gradient estimate. We need $[\sqrt r\,D_r^+(h P_0(V_ru))]\less\nu^{-1/3}D^2$. For the derivative on $V_r$ use its instantaneous derivative volume and \eqref{eq:tweightedpoint}. For a special target pair $[\sup\sqrt r|V_r|]$ with instantaneous $D_ku$. For ordinary $N\ge2$, pair $[rD_ku]$ with $\sup |V_r|/\sqrt r$. The exceptional ordinary $N=1$ has fixed label: split at $r=\nu^{1/3}$, inner use $\sqrt r\le\nu^{1/6}$ and $[D_ku]$, outer use $\sqrt r\le\nu^{-1/6}r$ and the $L_t^4$ estimates in Proposition \ref{prop:reverse} and \eqref{eq:pcaps}. This is $\nu^{-5/16}E^2$ outside and $\nu^{-1/3}E^2$ inside. Signed opposite pair sum is an $\ell^2$ product. The flux is regular at the axis and wall-zero. Therefore the slow-time right side has area $L_s^2$ norm at most $C\nu^{-5/6}D^2$, giving $\sup\norm{\sqrt r C_m'}\less\nu^{-5/6}D^2$. Pairing with the integrated $\sqrt rV_r$ point yields $L[rG]\less\nu^{-5/6}L^{-1/2}D^2E$ and ordinary cost $CBD$.

\subsection{High mean interactions}
The mean swirl endpoint and axial area energy give $\sup\norm{M,rq}_{\dd r}\less\nu^{-1/2}D^2$. In a high label, the physical point caps for $V_h/r,V_3$ give the advective force bound $\nu^{-1/2}D^2\cdot\nu^{-1/2}L^{-5/2}E\cdot L^2=\nu^{-1}L^{-1/2}D^2E\less\nu^{-3/4}D^2E$. The curvature term is no larger. For mean derivatives, use their actual $L_t^4\dd r$ bound and the viscosity-free radial $L_t^4$ point, multiplying by the high label $L$, giving $\nu^{-1}L^{-1/2}D^2E$ again. These are precisely the Cartesian angular and axial weights of the force norm, not extra angular derivatives of an arbitrary mean. All terms carry the stronger $e^{2bt}$ wave weight, obtainable from the high graph directly. This completes Proposition \ref{prop:sources}.

\section{Autonomous splitting and closure}\label{sec:closure}
Fix an existing smooth solution on $[0,T]$. We do not assume any small graph bound in this construction. The lift and drive in this section are their low-mode components; the actual poloidal coefficient $P$ retains all its modes.

Let $\Pi_\lo$ be projection onto the finite set of nonzero low Fourier modes. Define $w_S$ by the zero-data equation
\[
 (\partial_t+W\partial_z-\nu\Delta+\nu P_o)w_S
 =\Pi_\lo F_E(P,u_{\rm lift}+u_{\rm drv}+w_S).
\]
This is a linear equation for $w_S$: the full actual $P$ is a known coefficient. The projection commutes with the scalar heat operator and all displayed radial multipliers. For fixed viscosity, Galerkin approximation using the scalar Dirichlet Laplacian in the finite Fourier subspace constructs a unique solution. In physical area energy the transport term is skew, and the extra multiplier $P\cdot\nabla h/h$ is bounded on the given smooth interval. The usual energy continuation gives existence over the entire interval. For the $\dd r$ energy one also has, after integration of the radial transport term, a zeroth-order cost controlled by $\sup|V_r|/r$ in a regular scalar-product pairing: alternatively use $\norm{u/r}\less\norm{D_ku}$, bounded $\sup|V_r|$, and Young at fixed $\nu$. There is no need to assume bounded $V_r/r$ at the exceptional spin-zero component. Positive-time parabolic regularity in Cartesian scalar coordinates, or regular approximations of the finite system, gives the regular axis and Dirichlet conditions. The source is wall-zero; Lemma \ref{lem:raised} applies with zero initial form. Restrictions of this solution to shorter intervals agree by uniqueness.

Define $g_S=\Pi_\lo F_E(P,u_{\rm lift}+u_{\rm drv}+w_S)$, the actual source in the preceding equation. Put $u_S=u_{\rm lift}+u_{\rm drv}+w_S$ and $u_{\rm ord}=u_{\lo}-u_S$. The latter solves the flat zero-data scalar equation with source
\[
 g_{\rm ord}=g_{\rm lift}+\nu C_0+G-i\ell A_0 u+
 \Pi_\lo F_E(P,u_{\rm ord}+u_{\hi}).
\]
The mean quantities and $u$ in the linear terms are those of the actual solution. Define
\begin{align*}
 D_{\rm h}(T)=D(T)&=d+\norm{e_P}_{\ell^2_\lo}+\norm{e_H}_{\ell^2_\hi}
        +\norm{e_O}_{\ell^2_\lo}+\norm{e_S}_{\ell^2_\lo},\\
 e_P&={\cal P}_\ell,\quad e_O=\nu^{-1/2} L[r g_{\rm ord}],\\
 e_S&=\nu^{-1/2}L^2[g_S]_{\V'}+\nu^{-1/6} L^{5/3}[g_S],\\
 e_H&=\sup_{t\le T}\norm{e^{2bt}V_\ell}_\X+
             \sqrt\nu\norm{e^{2bt}\nabla V_\ell}_{L^2(0,T;\X)} ,
 \qquad B=\nu^{-4/3}D(T)^2.
\end{align*}
On a smooth interval these are finite actual quantities. The input budgets used in Sections \ref{sec:special} and \ref{sec:sources} are their sums with the modal initial budgets; the square sum of these combined input budgets is $O(D^2)$. The low ordinary caps follow from the actual raw cost $e_O$. The new special response caps follow from Lemmas \ref{lem:weighted} and \ref{lem:raised}. The explicit lift and drive use \eqref{eq:scaps}, with the drive depending on the actual $P$. There is no uniform-cap assumption in the construction of $w_S$.

The wave sources in the poloidal equation and the mean sources have rough inverse costs bounded by $C(\sqrt B+B)D$ by the physical source lemma of Section \ref{sec:sources}. The raw low ordinary scalar cost is bounded by $C(d+(\sqrt B+B+\nu^{1/4})D)$, by the ordinary part of Proposition \ref{prop:reverse}, the lift error and the mean/viscous scalar estimate. The two special source costs satisfy
\[
 \norm{e_S}_{\ell^2_\lo}\less \nu^{-2/3}D^2=\sqrt B D
\]
by the special parts of Proposition \ref{prop:reverse}. This does not use an ordinary cap for $w_S$.

\paragraph{Recovering the entire poloidal graph.}
For each low mode let $u_{\rm ref}$ solve the flat scalar equation with the actual initial value and the actual base drive $g_b$ only. Then $h_u=u-u_{\rm ref}$ is zero-data and has the sum of the ordinary mean and viscous terms and the two reverse sources. The raw ordinary estimates and Lemma \ref{lem:weighted} give its toroidal first-two norm
\[
 L\sup\norm{e^b\kappa^2\Omega_h}
  +\sqrt\nu L[\kappa^2D_k\Omega_h]
 \less ( \sqrt B+B+\nu^{1/4})D
\]
in square sum, where $\Omega_h=\operatorname{sgn}(\ell)h_u/\kappa$.
Reconstruct a physical adjusted velocity using the actual $\Phi,W_p$ and $\Omega_{\rm ref}=\operatorname{sgn}(\ell)u_{\rm ref}/\kappa$. It is solenoidal, has the same initial value, regular axis and the actual no-slip boundary conditions. In \eqref{eq:coupled1}--\eqref{eq:coupled2} its modified sources are
\[
 g'=g+2\nu n\ell T\Omega_h,\qquad
 \chi'=-2\nu n\ell W_p/\kappa^4 .
\]
The first correction has the original rough cost by Lemma 14.15 of \cite{CMWZ} (see the imported estimates); the second has cost at most $C\sqrt\nu[W_p]\less\nu^{1/4}L^{-1/4}e_P$. The rough triple is realized by the actual velocity force formula in the imported flat estimates. Applying Lemmas 19.4 and 19.5 of \cite{CMWZ} to this adjusted velocity therefore controls the \emph{whole} $e_P$ of the actual poloidal field:
\[
 \norm{e_P}_{\ell^2_\lo}\less d+(\sqrt B+B+\nu^{1/4})D .
\]
This recovery is essential: a first-two scalar response alone would not control the wall-layer poloidal graph.

\paragraph{High output.}
The high physical equation is the original flat equation, not a transformed operator with variable coefficients. The high wave source has raw $\Y$ norm $\less\nu^{-1/6}D^2$ and the mean-wave source $\less\nu^{-3/4}D^3$ with time weight $e^{2bt}$ (Section \ref{sec:sources}). Pressure gauges can be added because they are periodic scalar gradients. Proposition 21.1 of \cite{CMWZ}, at the common shift $2b$ chosen small enough, gives
\[
 \norm{e_H}_{\ell^2_\hi}\less d+\sqrt B D+\nu^{1/12}BD.
\]
All four estimates together yield
\begin{equation}\label{eq:recurrence}
 D(T)\le C_0d+C_1(\nu^{1/4}+\sqrt B+B)D(T).
\end{equation}
At $T=0$ the two source costs vanish and the two initial physical graphs are bounded by $C_{\rm init}d$ by Lemma 17.6 of \cite{CMWZ}. Every integrated budget is continuous in $T$ on a smooth interval; the suprema are continuous by strong regularity and completeness of the modal squares (first work with smooth data). In particular the special solution is consistent on shorter intervals. Choose $C_*\ge\max(C_0,C_{\rm init})$ and bootstrap $D\le 2C_*d$. Then $B\le4C_*^2\epsilon^2$; sufficiently small fixed $\epsilon,\nu_0$ make the last coefficient in \eqref{eq:recurrence} less than $1/4$. The strict improvement and continuity give $D\le2C_*d$ throughout the maximal smooth interval.

\subsection{Global continuation and decay}
At each fixed positive viscosity the preceding graph gives finite $L_t^2L_x^\infty$ on every finite interval before the maximal strong existence time. For the finitely many low modes this follows from \eqref{eq:pcaps} and the scalar volume and derivative caps by wall GN. For high modes the point norm is square-summed with reciprocal factor $L^{-5/2}$, summable on the one-dimensional signed helical lattice. The axisymmetric mean has bounded radial volume and derivative in $L_t^4L_r^2$, so the same GN proves its integrability. Test the projected physical perturbation with the no-slip Stokes operator $Av$. The base advection and shear cost $C\norm{\nabla v}_2\norm{Av}_2$ by pipe Poincare. The nonlinear term costs $\norm v_\infty\norm{\nabla v}_2\norm{Av}_2$. Thus
\[
 {d\over dt}\norm{\nabla v}_2^2+\nu\norm{Av}_2^2
 \le C_\nu(1+\norm v_\infty^2)\norm{\nabla v}_2^2 .
\]
Gronwall and the standard fixed-viscosity local strong existence theorem in $H^1$ exclude finite-time loss of strong existence. For $H^2$ data approximate by the Stokes semigroup, which preserves the symmetry and axial projection. The graph estimates are uniform on finite horizons at the fixed viscosity. Strong compactness/uniqueness, or standard continuous dependence of local strong solutions together with the preceding uniform $H^1$ continuation estimate, passes to $H^2\cap H^1_0$ data. The special component passes as the solution of its finite projected linear equation; its source norms are bounded by lower semicontinuity. No uniform higher Sobolev bound as $\nu\downarrow0$ is asserted.

The physical graph provides $e^{bt}$ weighted wave volume, by the original poloidal reconstruction and scalar volume cap. Hence $\norm{v_{\ne0}(t)}_2\less de^{-bt}$. The actual mean starts from zero and its shear transport is absent because its radial velocity is zero. Its stress has physical area-space $L^2_t$ norm with weight $e^{2bt}$ bounded by $CD^2$. Dirichlet disk coercivity and the mean energy identity give, with $Y=\norm{(M,q)}_2^2$,
\[
 Y'+c\nu Y\less\nu^{-1}\norm{\mathcal R(t)}_2^2 .
\]
Here $\mathcal R=(T_\theta,T_3)$ is the radial Reynolds stress defined in Section~\ref{sec:sources}; the mean swirl self-convection is radial pressure and does not enter this energy. Because $4b\ge c\nu$ for small $\nu$, convolution gives $Y(t)\less\nu^{-1}d^4e^{-c\nu t}$. Taking square roots completes the theorem.

\paragraph{Scope.}
The proof is in the fixed compatible nonzero pitch subspace, with zero initial full axial mean. It neither treats arbitrary zero-mean initial data nor asserts sharpness of the exponent, uniformity in the pitch, or an unrestricted coordinate-map estimate. The special-source decomposition replaces a false generic weak-force inverse; it does not supply an unrestricted linear forcing theorem. The literature comparison in the introduction is a targeted comparison, not a claim of priority.

\appendix
\section{Axis localization and scalar heat estimates}\label{app:details}
This appendix spells out the localization and heat estimates used in Section~\ref{sec:sources}.
All fields and stresses here are physical, with no coordinate strain.
The constants depend on the fixed pitch and period. In particular a mode
with $N=1$ has fixed $L$; no estimate uniform as the pitch tends to zero
is intended.

\subsection{The exceptional same-sign poloidal pair}\label{app:axis}
Suppose $N_a=N_b=1$ and the signs agree. The output has angular order
$2$ up to sign. Write $p_{ab}=v_{p,a}v_{p,b}$, and choose a smooth radial
cutoff $\eta$ that is zero near the axis and one outside a fixed inner
collar. The pressure used here is $\eta p_{ab}$ together with the
kinetic-dot-product gradient already removed in Section~\ref{sec:sources}.
There is no pressure proportional to the nonzero constant $p_{ab}(0)$
times the output angular factor. For the vorticity-product force $F$,
\[
 F-\nabla(\eta p_{ab})
 =\eta(F-\nabla p_{ab})+(1-\eta)F-\eta' p_{ab}e_r.
\]
The first term is the outer-collar estimate of Section~\ref{sec:sources}.
The last term is supported at a fixed positive radius and is bounded
using instantaneous volume and integrated point estimates for $v_p$.
It remains to estimate the middle term.

Set $B_1^\Phi=\Phi'-\Phi/r$. The equation for $T\Phi=W_p$, at $N=1$,
has the exact integrated form
\[
 \left(\frac{r^2B_1^\Phi}{\kappa^2}\right)'
 =\frac{r^2}{\kappa^2}
   \left(W_p+L^2(1+2/\kappa^2)\Phi\right).
\]
Regularity selects the zero integration constant at the axis. On a
fixed inner collar $\kappa\asymp1$ and $\rho\ge c>0$. Cauchy--Schwarz
in the integral from zero to $r$ therefore gives
\[
 |B_1^\Phi(r)|\le C\sqrt r
 \bigl(\|W_p\|_{L^2(0,a_0)}+\|\Phi\|_{L^2(0,a_0)}\bigr)
 \le C\sqrt r\,E.
\]
Moreover $v_p=(iV_r-B_1^\Phi)/(\ell h)$, and the radial point estimate
in \eqref{eq:pcaps} controls $V_r$. Thus the inner instantaneous point
of $v_p$ is bounded by $CE$. The instantaneous inner volume of $W_p$
is bounded by the wall-weighted graph, while
$[\sup|V_r,v_p|]\le C\nu^{-1/8}E$. The two components of $F$ are sums of
\[
 -\frac{v_{p,a}W_{p,b}}{\ell_b h},\qquad
 \frac{V_{r,a}W_{p,b}}{\ell_b h}
\]
and the terms with $a,b$ interchanged. Their inner $L^2_tL^2(\dd r)$
norm is at most $C\nu^{-1/8}E_aE_b$. The output multiplier in $\Y$
is fixed in this case. This proves the exceptional estimate without
dividing a spin-zero component by $r$. Opposite signs have zero axial
output and enter the actual mean stresses instead.

\subsection{A spin-filtered heat endpoint}\label{app:spin}
Let $B_j=\partial_{rr}+r^{-1}\partial_r-j^2/r^2$ and
$D_+=\partial_r+2/r$. Subscripts $D$ and $R$ indicate respectively
Dirichlet wall data and the Robin condition $f'(1)+2f(1)=0$.
Use the natural radial area space $L^2(r\dd r)$ and the stronger space
\[
 W_* = L^2(r^{-1}\dd r).
\]
For regular spin-two inputs the intertwining identities are
$B_1D_+=D_+B_2$ and
$e^{tB_{1,D}}D_+=D_+e^{tB_{2,R}}$. In particular
\begin{equation}\label{eq:spinendpoint}
 \sup_s\left\|\int_0^s D_+e^{tB_{2,R}}F(s-t)\dd t\right\|_{W_*}
 \le C\|F\|_{L^2_sW_*}.
\end{equation}
Here the endpoint is a statement about these spin-filtered scalar heat
operators. It is not an assertion about a general Stokes kernel or an
unrestricted critical-weight heat operator.

First, in the area space $A_2=-B_{2,R}$ is positive self-adjoint and
integration by parts gives
\[
 \|D_+f\|_{L^2(r\dd r)}^2
 =\int_0^1(|f'|^2+4|f/r|^2)r\dd r+2|f(1)|^2
 =\|A_2^{1/2}f\|_{L^2(r\dd r)}^2.
\]
The positive boundary term is essential. Consequently
$U=D_+A_2^{-1/2}$ is an isometry into the spin-one space. For a test
function $z$, spectral calculus yields
\[
 \int_0^\infty\|A_2^{1/2}e^{-tA_2}U^*z\|^2\dd t
 \le\frac12\|z\|^2.
\]
Duality at each fixed endpoint proves \eqref{eq:spinendpoint} in
the unweighted area space. It also proves the localized bound when
source and target annuli have comparable radii, since the multiplier
converting area measure to $W_*$ is comparable on those annuli.

For completeness consider separated radial annuli with radii $r_i,r_j$
and $d=\max(r_i,r_j)$. Transfer $D_+$ to the source variable in the
Dirichlet spin-one kernel. Its radial expression is
$-(\partial_xK_1-K_1/x)$; the Dirichlet wall term and the regular-axis
term vanish. Scalar heat kernel bounds on the smooth disk and their
first spatial derivatives give, for small times, respectively
$Ct^{-3/2}e^{-cd^2/t}$ and $Ct^{-2}e^{-cd^2/t}$ after one more target
derivative. Such bounds follow from local scaled parabolic estimates
and semigroup splitting; the underlying Gaussian estimates are also
discussed in \cite{Daners}. Spin-one vanishing at the target axis
improves the bound by a factor $r_i$ when $r_i\ll r_j$.
Taking the $L^2_t$ norm gives $Cd^{-2}$ in general and $Cr_i/r_j^3$
in the latter case. Large times obey the same bounds by the spectral
gap and semigroup splitting.

Spatial Cauchy--Schwarz contributes the area factor $r_ir_j$.
The $W_*$ multiplier ratio is $r_j/r_i$. The resulting off-diagonal
operator coefficients are therefore
\[
 C\frac{r_i}{r_j}\quad(r_i\ll r_j),\qquad
 C\left(\frac{r_j}{r_i}\right)^2\quad(r_j\ll r_i).
\]
Both are summable on dyadic annuli. Combining the finitely overlapping
diagonal bands with these two off-diagonal sums proves
\eqref{eq:spinendpoint}. This proof does not integrate a
$t^{-1/2}$ operator norm at the time endpoint.

For the physical swirl,
$M_s-B_1M=-\nu^{-1}D_+T_\theta$, initially zero. The stress estimate
$\|T_\theta\|_{L^2_tW_*}\le CD^2$ from Section~\ref{sec:sources},
and $\dd s=\nu\dd t$, now imply
\[
 \sup_s\|M/\sqrt r\|_{L^2(\dd r)}\le C\nu^{-1/2}D^2.
\]
The conversion from physical to slow time accounts for the entire
power of viscosity in this bound.

\subsection{The noncritical radial heat gradient bound}\label{app:mr}
The $L^4_tL^2(\dd r)$ mean-gradient estimate uses the spatial Hilbert
space $\mathcal H=L^2(\D,|x|^{-1}\dd x)$, whose radial norm is precisely
$L^2(\dd r)$ after angular integration. For scalar Dirichlet heat,
\[
 \left\|\nabla\int_0^s e^{(s-\tau)\Delta_D}
                \operatorname{div}F(\tau)\dd\tau\right\|_{L^4_s\mathcal H}
 \le C\|F\|_{L^4_s\mathcal H}.
\]
One may establish this bound by annulus localization in the fixed
Hilbert space, keeping the time operator intact. On comparable annuli
the weights have bounded ratio; the unweighted $L^2$ bound is the
divergence-form spectral energy estimate. For separated annuli the
mixed spatial derivative of the scalar kernel satisfies
$Ct^{-2}e^{-cd^2/t}$, and its time derivative satisfies
$Ct^{-3}e^{-cd^2/t}$. Area factors and the multiplier ratio
$(r_j/r_i)^{1/2}$ give summable off-diagonal coefficients in both
directions. In particular
\[
 \int_0^\infty t^{-2}e^{-cd^2/t}\dd t\le C d^{-2}.
\]
Multiplying this by $r_ir_j(r_j/r_i)^{1/2}$ yields summable annulus
coefficients, and proves the weighted $L^2$ time bound off the diagonal.
The resulting Hilbert-valued causal time kernel has size
$C/t$, time derivative size $C/t^2$, and the preceding $L^2$ bound.
The time Calder\'on--Zygmund argument then gives $L^4$ boundedness;
large-time contributions use the disk gap. The angular spin projections
are bounded and the cylindrical derivatives are the corresponding
Cartesian gradient/divergence components. Thus this is a scalar disk
heat estimate with one spatial Hilbert weight throughout.

Applying it to the actual mean stress and rescaling $s=\nu t$ gives
\[
 \|(M',M/r,q')\|_{L^4_tL^2(\dd r)}
 \le C\nu^{-1}\|(T_\theta,T_3)\|_{L^4_tL^2(\dd r)}
 \le C\nu^{-1}D^2.
\]
Unlike \eqref{eq:spinendpoint}, this weight is noncritical and requires
no spin-endpoint extrapolation.

\section*{AI disclosure and license}
AI tools were used for mathematical development, drafting, literature
comparison and review of fixed manuscripts. OpenAI Codex assisted with
preparation and checking of this submission. The text was primarily
AI-generated. The author reports that the contribution has not yet been
personally checked and understood. AI-assisted reviews and finite checks
are not human peer review or full Lean formalization.
This article and its accompanying scholarly material are distributed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.

\begin{thebibliography}{99}
\bibitem{CMWZ} Q. Chen, N. Masmoudi, D. Wei, Z. Zhang,
\emph{Transition threshold conjecture for the pipe Poiseuille flow},
arXiv:2612.46348v1 (2026), \url{https://arxiv.org/abs/2612.46348}.
\bibitem{CWZ} Q. Chen, D. Wei, Z. Zhang,
\emph{Linear stability of pipe Poiseuille flow at high Reynolds number regime},
Comm. Pure Appl. Math. 76 (2023), 1868--1964.
\bibitem{Meng} W. Meng, \emph{Stability and optimal transient growth of pipe Poiseuille flow},
Hexagon 2701.00181v1 (2027), \url{https://hexagonmath.org/2701.00181v1}.
\bibitem{Hao} R. Hao, \emph{Enlarging the stability radius of pipe Poiseuille flow from $\nu^{7/8}$ to $\nu^{5/6}$ under zero initial axial mean: a conditional result},
Hexagon 2701.01165v1 (2027).
\bibitem{Li} R. Li, \emph{Pipe Poiseuille flow under perturbations with zero axial mean: the stability exponent $2/3$}, Hexagon 2701.02839v2 (3 January 2027), Theorem 1.2, Statement 9.3, and Section 11, \url{https://hexagonmath.org/2701.02839v2}.
\bibitem{MTL} A. Mahalov, E. S. Titi, S. Leibovich, \emph{Invariant helical subspaces for the Navier--Stokes equations}, Arch. Rational Mech. Anal. 112 (1990), 193--222.
\bibitem{LFMNT} M. C. Lopes Filho, A. L. Mazzucato, D. Niu, H. J. Nussenzveig Lopes, E. S. Titi, \emph{Planar limits of three-dimensional incompressible flows with helical symmetry}, J. Dynam. Differential Equations 26 (2014), 843--869, arXiv:1304.2082.
\bibitem{Daners} D. Daners, \emph{Heat kernel estimates for operators with boundary conditions}, Math. Nachr. 217 (2000), 13--41.
\end{thebibliography}
\end{document}